\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools,booktabs,microtype}
\usepackage{newtxtext,newtxmath}
\usepackage[width=6.24in,height=9.07in,headheight=15pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{enumitem,fancyhdr}
\usepackage[hypertexnames=false,hidelinks,pdftitle={The average size of the 3-Selmer group of elliptic curves having j-invariant 0},pdfauthor={Manjul Bhargava}]{hyperref}
\usepackage{xurl}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.25em,itemsep=3pt,topsep=5pt}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}

\theoremstyle{definition}
\theoremstyle{remark}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}

\newcommand{\Cl}{\mathrm{Cl}}\newcommand{\Pic}{\mathrm{Pic}}
\newcommand{\Nm}{\operatorname{N}}\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\eps}{\varepsilon}
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1}\enspace}

\newcommand{\ind}{\mathbf 1}

\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rk}{\operatorname{rank}}\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\av}{\operatorname{Avg}}

\allowdisplaybreaks[1]
\newcommand{\ph}{\widehat\phi}

\newcommand{\ztri}{\zeta_3}

\newcommand{\BB}{\mathcal B}
\newcommand{\AAa}{\mathcal A}

\title{The average size of the $3$-Selmer group of elliptic curves\\having $j$-invariant $0$}
\author{Manjul Bhargava}
\date{December 17, 2026}
\begin{document}
\maketitle
\vspace{-.225in}
\begin{abstract}
We determine the average size of the $3$-Selmer group of elliptic
curves over $\Q$ having $j$-invariant $0$, when these curves are
ordered by height. The average is approximately $5.41768$. More
precisely, for $E_k\colon y^2=x^3+k$, the average size of the
$3$-Selmer group exceeds the average size of the Selmer group of
the natural $3$-isogeny $E_k\to E_{-27k}$ by exactly $3$, even
when $k$ is restricted to any acceptable set of integers.
We also determine the average on fixing the global Selmer ratio of
the isogeny or the product of the Tamagawa numbers of $E_k$.
Our proof involves counting integral ternary cubic forms
having vanishing quartic Aronhold invariant and primitive Hessian.
\end{abstract}

\section{Introduction}

In joint work with Shankar~\cite{BS}, we proved that the average size of
the $3$-Selmer group of all elliptic curves over $\Q$, when ordered
by height, is $4$. The purpose of this article is to determine the
corresponding average for elliptic curves having $j$-invariant $0$.

\begin{thm}\label{t:main}
When elliptic curves over $\Q$ having $j$-invariant $0$ are ordered
by height, the average size of the $3$-Selmer group is
\[
  4+\frac23\,\rho=5.41768\ldots,
  \qquad\text{where}\quad
  \rho=\frac{229}{189}\cdot\frac{309}{182}
  \prod_{\substack{p\ge5\\p\equiv2\bmod3}}
     \left(1+\frac{2p(p-1)(p^2+1)}{3(p^6-1)}\right).
\]
\end{thm}

Every elliptic curve over $\Q$ having $j$-invariant $0$ is isomorphic
over $\Q$ to a unique curve
\begin{equation}\label{e:curve}
                      E_k\colon y^2=x^3+k,
\end{equation}
where $k$ is a nonzero sixth-power-free integer. Since the height of
$E_k$ is $27k^2$, ordering these curves by height amounts to ordering
them by $|k|$. For $k>0$ and $k<0$, respectively, the averages in
Theorem~\ref{t:main} are
\[
        4+\rho/3=4.70884\ldots\qquad\text{and}\qquad
        4+\rho=6.12652\ldots\,.
\]
These averages are unchanged if we count curves with repetitions
by allowing $k$ to range over all nonzero integers ordered by $|k|$.

The points $(0,\pm\sqrt k)$, together with the origin, form the
kernel of a $3$-isogeny
\[
                \phi=\phi_k\colon E_k\longrightarrow E'_k=E_{-27k}
\]
defined over $\Q$. Let $\ph$ denote the dual isogeny, and write
\[
 \AAa_k=\Sel_\phi(E_k),\qquad \BB_k=\Sel_{\ph}(E'_k),\qquad
 A_k=|\AAa_k|,\quad B_k=|\BB_k|,\quad S_k=|\Sel_3(E_k)|.
\]
In joint work with Elkies and Shnidman \cite{BES}, we determined the average of
$A_k$ and showed, in particular, that it can vary considerably with
congruence conditions on $k$. Our next result explains the effect
of these conditions on the average of $S_k$.

Following \cite{BES}, we call a set $\Sigma$ of nonzero integers
\emph{acceptable} if it is defined by sign conditions and congruence
conditions modulo a power of each prime $p$, with all $k$ satisfying
$p^2\nmid k$ allowed at every sufficiently large $p$. Examples
include the sixth-power-free integers and the positive squarefree
integers. We take averages over $0<|k|\le X$ as $X$ tends to infinity,
and assume that each family over which we take an average has
positive density.

\begin{thm}\label{t:difference}
Let $\Sigma$ be an acceptable set of integers. Then
\begin{equation}\label{e:difference}
                  \av_{k\in\Sigma}(S_k-A_k)=3.
\end{equation}
\end{thm}

To make the dependence of the average of $S_k$ on congruence
conditions explicit, recall that the local and global Selmer ratios
of $\phi=\phi_k$ are given by
\[
 c_v=c_v(\phi_k)=\frac{|E'_k(\Q_v)/\phi E_k(\Q_v)|}{|E_k[\phi](\Q_v)|},
 \qquad r_k=c(\phi_k)=\prod_v c_v .
\]
Then, by Theorem~\ref{t:difference} and \cite[Theorem~2]{BES}, we have
\begin{equation}\label{e:acceptable}
 \av_{k\in\Sigma} S_k=4+
    \prod_{v\le\infty}\frac{\int_{\Sigma_v}c_v(\phi_k)\,dk}
                              {\int_{\Sigma_v}dk}.
\end{equation}
Here $\Sigma_p$ is the closure of $\Sigma$ in $\Z_p$,
$\Sigma_\infty$ is the allowed part of $[-1,1]$, and $dk$ is
additive Haar measure. The factor at infinity is $1/3$, $1$, or
$2/3$, according as we allow positive $k$, negative $k$, or both.
We put $\nu=3$ for $k>0$ and $\nu=1$ for $k<0$, so that
$c_\infty=1/\nu$.

\subsection{The average size with given Selmer ratio}

For an elliptic curve $E$ over $\Q$ let $\tau_p(E)$ denote its
Tamagawa number at $p$, and put $\tau(E)=\prod_{p<\infty}\tau_p(E)$.
For sixth-power-free $k$, by \cite[Proposition~27]{BES}, we have
\begin{equation}\label{e:tamagawa}
      r_k=\frac{3^{\ind_{27\mid k}}}{\nu}\,
                           \frac{\tau(E'_k)}{\tau(E_k)}.
\end{equation}
In particular the global Selmer ratio is determined by the two
Tamagawa products, the sign of $k$, and whether $27$ divides $k$.

For $m\in\Z$ let $T_m$ be the set of nonzero integers $k$ for
which $c(\phi_k)=3^m$, and let $T_m^+$ and $T_m^-$ denote its
positive and negative parts. Bhargava, Elkies, and Shnidman
\cite[Theorem~5]{BES} showed that each $T_m$ has positive density
and that the average sizes of $\AAa_k$ and $\BB_k$ on $T_m$ are
$1+3^m$ and $1+3^{-m}$, respectively. For the full $3$-Selmer
groups we obtain the following result.

\begin{thm}\label{t:ratio}
Let $m\in\Z$. When $k$ ranges over $T_m$, the average sizes of
$\Sel_3(E_k)$ and $\Sel_3(E_{-27k})$ are
\[
                       4+3^m\qquad\text{and}\qquad 4+3^{-m},
\]
respectively. The same averages are obtained on intersecting
$T_m$ with any acceptable set of integers. We may also prescribe
either or both Tamagawa products, provided the resulting set has
positive density.
\end{thm}

In particular, for the curves for which the global Selmer ratio
is one, the average size of the $3$-Selmer group is exactly five.
Table~\ref{tab:ratio} gives the densities of the sets $T_m$,
$T_m^+$, and $T_m^-$, together with the two averages, for
$-3\le m\le3$. Densities are taken among all integers. They are
unchanged if we take relative densities among sixth-power-free
integers.
\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrrcc@{}}
\toprule
$m$&$\mu(T_m)$&$\mu(T_m^+)$&$\mu(T_m^-)$&
$\av S_k$&$\av S_{-27k}$\\
\midrule
$-3$&.0044&.0043&.0001&$4+1/27$&$31$\\
$-2$&.0680&.0637&.0043&$4+1/9$&$13$\\
$-1$&.2955&.2318&.0637&$4+1/3$&$7$\\
 $0$&.3996&.1678&.2318&$5$&$5$\\
 $1$&.1993&.0315&.1678&$7$&$4+1/3$\\
 $2$&.0323&.0008&.0315&$13$&$4+1/9$\\
 $3$&.0008&$<.0001$&.0008&$31$&$4+1/27$\\
\bottomrule
\end{tabular}
\caption{Densities and average sizes of the two $3$-Selmer groups on $T_m$.}
\label{tab:ratio}
\end{table}

\subsection{The average size with given product of Tamagawa numbers}

Suppose, for example, that $k$ is positive and sixth-power-free,
that $27\nmid k$, and that all the Tamagawa numbers of $E_k$
and $E_{-27k}$ are one. By \eqref{e:tamagawa} and
Theorem~\ref{t:ratio}, the two average sizes are then $13/3$ and
$7$, respectively. This family contains, for instance, all positive
squarefree $k\equiv3\bmod216$. What if we fix only the product
of the Tamagawa numbers of $E_k$?

Write $U_t=\{k\ne0:\tau(E_k)=t\}$. Since the only prime divisors
of $\tau(E_k)$ are $2$ and $3$, we may write $t=2^i3^j$. Let
$P_{ij}(z)$ be the coefficient of $x^i y^j$ in the product
\begin{equation}\label{e:generating}
  P(x,y,z)=\prod_p\int_{\Z_p}
     x^{v_2(\tau_p(E_k))}y^{v_3(\tau_p(E_k))}
                         z^{\log_3 c_p(\phi_k)}\,dk ,
\end{equation}
where the product is over the finite primes and $\Z_p$ has measure
one. The factors are given explicitly in Section~\ref{s:products}.

\begin{thm}\label{t:tau}
Let $i,j\ge0$ and $t=2^i3^j$. The density of $U_t$ is
$P_{ij}(1)>0$. The average size of the $3$-Selmer group of $E_k$,
as $k$ ranges over $U_t$, is
\[
                       4+\frac23\,\frac{P_{ij}(3)}{P_{ij}(1)} .
\]
If we restrict to positive or negative $k$, the factor $2/3$ is
replaced by $1/3$ or $1$, respectively. The same statements hold
for sixth-power-free integers, with density taken relative to
these integers.
\end{thm}

In particular, when $\tau(E_k)=1$ the average is approximately $6.0061$. We give the averages for the
first few values of $t$ in Table~\ref{tab:tau}.
\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrrr@{}}
\toprule
 & &\multicolumn{3}{c}{Average size of $\Sel_3(E_k)$}\\
\cmidrule(l){3-5}
$t$&$\mu(U_t)$&$k>0$&$k<0$&Both signs\\
\midrule
1&.4896&5.0031&7.0092&6.0061\\
2&.2477&4.6024&5.8071&5.2047\\
3&.1623&4.2784&4.8353&4.5569\\
4&.0303&4.3988&5.1965&4.7977\\
6&.0519&4.1759&4.5278&4.3519\\
\bottomrule
\end{tabular}
\caption{Densities and averages for a given product of Tamagawa numbers.}
\label{tab:tau}
\end{table}

\subsection{The method of proof}

One might hope to determine $S_k$ from the orders of the two isogeny
Selmer groups. The difficulty is apparent from the exact sequence
\begin{equation}\label{e:exact}
  0\longrightarrow\AAa_k\longrightarrow\Sel_3(E_k)
                   \xrightarrow{\phi}\BB_k ,
\end{equation}
valid when $k$ and $-3k$ are nonsquares. Indeed the last map need
not be surjective. For example, both $k=17$ and $k=137$ give
$(A_k,B_k)=(1,9)$, whereas $S_{17}=9$ and $S_{137}=1$.\footnote{These
computations can be made in Magma using
\texttt{ThreeIsogenySelmerGroups} and \texttt{ThreeSelmerGroup} on
\texttt{EllipticCurve([0,k])}.}
Thus the orders of the two isogeny Selmer groups do not tell us
which elements of $\BB_k$ lift to the full $3$-Selmer group.

Koymans and Smith \cite{KS} studied the distribution of $3$-Selmer
groups in the cubic twist family $k=dn^2$, with $d$ fixed. Here
both the square class of $k$ and its square part vary.

To count the lifts, we use the correspondence in \cite{BS}
between $3$-Selmer elements and ternary cubic forms. In our family
the quartic invariant of the ternary cubic form vanishes. 
Just as
in the work of Alp\"oge, Shnidman, and the author~\cite{ABS} on
$2$-Selmer groups in cubic twist families, we are thus led to
count integral orbits on a hypersurface. Here the hypersurface
has degree four, and the vanishing of its defining invariant has
a useful geometric consequence. The Hessian of the ternary cubic
is a product of three linear forms over $\overline\Q$. The
Galois action on the three lines gives precisely the image of
the Selmer element in $\BB_k$, up to sign.

Thus, outside the two exceptional square classes, the $A_k$
elements in the kernel of \eqref{e:exact}
correspond to the cubics whose Hessian has a rational linear factor.
It remains to count those whose three Hessian lines are conjugate.
Let $C$ be the cubic field of definition of one of the lines.
The ternary cubic then takes the particularly simple form
\[
                     x\longmapsto\Tr_{C/\Q}(\alpha x^3)
               \qquad (x\in C).
\]
Requiring the Hessian to be primitive leads to an invertible ideal
of a cubic order $R$ in $C$ whose cube represents the class of
the codifferent of $R$. Conversely, the cube roots of this class,
together with a choice of unit modulo cubes and an orientation,
give the desired integral models. A suitable choice of the sextic
invariant ensures that every model so obtained is everywhere locally
soluble, and that each Selmer element is counted with the same
weighted multiplicity.

The average number of cube roots of the class of the different of
a cubic field is one \cite[Theorem~3]{C}. By inversion the same is
true of the codifferent. Here we must also allow nonmaximal orders
and impose congruence conditions on their discriminants.
By \cite[Theorem~10]{C}, we may replace the number of cube roots,
on average, by a product of local factors. After this replacement
the contribution of a field to the normalized sum in
\eqref{e:orders} is $6r_k$ or zero. The fields giving $6r_k$
correspond to the pairs $\{b,-b\}$ of nonzero elements of $\BB_k$. Thus for fixed
$r_k=r$ we are led to average $3r(B_k-1)$. Since $B_k$ has
average $1+1/r$, we obtain \eqref{e:difference}.

In applying \cite[Theorem~10]{C}, we first fix the square part of
$k$. To sum over the square parts, we use the bound of Pagano
\cite{P} for the second moment of $3$-torsion in quadratic class
groups, also proved in \cite[Theorem~4]{B}.

In Section~\ref{s:prim} we establish the two interpretations of
the count of integral ternary cubic forms, in terms of cubic
orders and in terms of Selmer elements. In Section~\ref{s:genus}
we evaluate the local factors, apply the result on cubic orders,
and prove Theorems~\ref{t:main}--\ref{t:tau}.

\section{Integral ternary cubic forms with vanishing Aronhold invariant}
\label{s:prim}\label{s:raw}

Let $I$ and $J$ denote the invariants of degrees four and six,
respectively, of a ternary cubic form $f$, normalized as in \cite{BS}.
We use the action of $\PGL_3$ given by
$f(x)\mapsto(\det g)^{-1}f(gx)$. Over $\Z$ this gives just the usual
action of $\SL_3(\Z)$, since $g$ and $-g$ act in the same way.
For a smooth cubic $f=0$, the Jacobian is $y^2=x^3-(I/3)x-J/27$.
By \cite[Propositions~28 and~29]{BS}, the elements of the
$3$-Selmer group of this curve correspond bijectively to the
everywhere locally soluble $\PGL_3(\Q)$-orbits of forms having
invariants $I$ and $J$.

We show that when the quartic Aronhold invariant $I$ vanishes,
one can choose integral models for which local solubility is automatic and every Selmer
element gives the same weighted number of integral orbits.
Let $B_f$ denote the symmetric trilinear form with $B_f(x,x,x)=f(x)$.
We require $B_f$ to be integral. Equivalently, $f$ has integral
coefficients, those of $x_i^2x_j$ for $i\ne j$ are divisible by
$3$, and that of $x_1x_2x_3$ is divisible by $6$. We also require the Hessian
\[
             H_f(x)=\det B_f(x,-,-)
\]
to be primitive, i.e., its coefficients have greatest common divisor
one. This normalization of the Hessian is $1/216$ times the
determinant of second partial derivatives.

Write $t(f)=4J(f)/729$, and let $\mathcal M(t)$ denote the number of
$\SL_3(\Z)$-orbits satisfying these two conditions and having
$I(f)=0$ and $t(f)=t\ne0$, each counted with weight the reciprocal
of the order of its stabilizer. For a nonzero sixth-power-free
integer $k$, set
\begin{equation}\label{e:Tk}
 d_2=\begin{cases}2&k\equiv16\bmod64,\\1&\text{otherwise},\end{cases}
 \qquad \Delta_k=-108(3/d_2)^6 k .
\end{equation}
Thus the Jacobian for $t=\Delta_k$ is $E_{-27\Delta_k/4}=E_{(9/d_2)^6k}$,
which is isomorphic to $E_k$. The division by $d_2^6$ accounts
for good reduction at $2$ \cite[Lemma~26]{BES}. The extra factor
$3^6$ will allow us to treat all the curves uniformly at $3$.

\begin{thm}\label{t:prim}
Every form counted by $\mathcal M(\Delta_k)$ is everywhere locally soluble.
Each element of $\Sel_3(E_k)$ contributes the same mass to this
count, and
\begin{equation}\label{e:prim}
          \mathcal M(\Delta_k)=\frac{9\tau(E_k)}{|E_k[3](\Q)|}\,S_k .
\end{equation}
In particular, if $E_k$ has no nonzero rational point of order
three, each Selmer element gives exactly $9\tau(E_k)$ integral
orbits.
\end{thm}

\subsection{The cubic algebra of the Hessian}\label{s:fundforms}

Let $F$ be $\Q$ or $\Q_p$. Over $\overline F$ a smooth plane
cubic $f=0$ with $I(f)=0$ is projectively equivalent to the
Fermat curve. Indeed the two curves have the same $j$-invariant, and on taking a flex as
origin each is embedded by the linear system of three times the
origin. The Hessian is therefore a product of three independent
linear forms. Let $C$ denote the cubic \'etale $F$-algebra
corresponding to the action of Galois on these three lines. Then
\begin{equation}\label{e:trace}
             f(x)=\Tr_{C/F}(\alpha\, l(x)^3), \qquad
      l:F^3\xrightarrow{\sim} C,\quad \alpha\in C^\times .
\end{equation}
Indeed, normalize the three linear factors to take the value one
at a common $F$-rational vector off the lines. They give the
three components of $l$ in embedding coordinates, and the three
diagonal coefficients of $f$ in these coordinates are the
conjugates of $\alpha$. By unique factorization the only choices
in \eqref{e:trace} are an automorphism of $C$ and the replacement
$(l,\alpha)\mapsto(zl,z^{-3}\alpha)$ for $z\in C^\times$.

We record how $C$ determines the image of the covering class
under the isogeny $\phi$. Write
\[
 M=E_k[\phi],\qquad M^\vee=E'_k[\ph].
\]
These are one-dimensional $\F_3$-spaces with the quadratic
characters of $k$ and $-3k$, respectively. When $t=\Delta_k$, the
nine flexes are a torsor for $E_k[3]$, since they form the fibre
above zero of the covering $P\mapsto[3P-H]$, where $H$ is the
class of a line section. The three triples of flexes on the
Hessian lines are the cosets of $M$. Indeed, let $\ztri$ be a
primitive cube root of unity. On the Fermat cubic the automorphism
$\diag(1,\ztri,\ztri^2)$ fixes no point, so it is a translation.
It preserves each coordinate line and commutes with
$\diag(1,1,\ztri)$, which fixes a flex chosen as origin. Its
translation point therefore lies in the kernel of $1-\ztri$,
namely $M$.

Thus the Hessian lines form the $M^\vee$-torsor representing the
image of the covering class, up to sign. In particular, over
$\Q_p$ the algebras of soluble orbits are precisely those
corresponding to the elements of the Kummer image
\[
       L_p=E_k(\Q_p)/\ph E'_k(\Q_p)\ \subseteq\ H^1(\Q_p,M^\vee),
\]
since $E_k(\Q_p)/3E_k(\Q_p)$ maps onto $L_p$. Over $\Q$, the
Hessian is reducible precisely when the image class is zero.
Otherwise $C$ is a cubic field. Its three embeddings recover
the image class up to sign, since each permutation of $\F_3$
is affine and changing the origin changes a cocycle by a
coboundary.

\subsection{Cubic orders and the primitive Hessian}

For an order $R$ in $C$, write $R^\vee$ for its trace dual.
Recall that $R$ is Gorenstein if $R^\vee$ is invertible as an
$R$-ideal. We shall need the following criterion.

\begin{lemma}\label{l:indexform}
In \eqref{e:trace} let $D$ be the discriminant of the basis
$l(e_1),l(e_2),l(e_3)$ of $C$. Then
\begin{equation}\label{e:index}
       H_f(x)=D(\Nm\alpha)\Nm l(x),\qquad
       t(f)=D^3(\Nm\alpha)^2 .
\end{equation}
Let $L$ be the lattice spanned by this basis over $\Z$ or $\Z_p$,
and put $R=(L:L)=\{z\in C:zL\subseteq L\}$. Then $B_f$ is
integral and $H_f$ is primitive if and only if $L$ is an
invertible $R$-ideal and
\begin{equation}\label{e:gor}
                        \alpha L^3=R^\vee .
\end{equation}
In this case $R$ is Gorenstein and, over $\Z$, $\disc R=t(f)$.
\end{lemma}
\begin{proof}
The Fermat cubic has $H_f=x_1x_2x_3$ and $J=729/4$ by
\cite[(2)]{BS}. The determinant of the matrix of the three
linear factors of \eqref{e:trace} in embedding coordinates has
square $D$. The two transformation laws give \eqref{e:index}.

Suppose that $B_f$ is integral and $H_f$ is primitive. Work
locally at $p$. After a finite unramified extension we can choose
$v\in L$ at which the Hessian is a unit, since its reduction is
a nonzero polynomial. Then $v$ is invertible in the extended algebra by \eqref{e:index},
and the pairing $(x,y)\mapsto\Tr(\alpha vxy)$ on $L$ is perfect.
Hence, putting $L_0=v^{-1}L$ and $\alpha_0=\alpha v^3$, we have
\[
        \alpha_0L_0\subseteq\alpha_0L_0^2\subseteq L_0^\vee
                       =\alpha_0L_0 .
\]
The inclusions follow from $1\in L_0$ and trilinear integrality.
Thus $L_0$ is a ring and equals the multiplier ring $R$ of $L$.
This gives $L=vR$ and \eqref{e:gor} after extension. Both
invertibility and \eqref{e:gor} descend by faithful flatness,
since $R$, $(R:L)$ and the trace dual commute with flat base change.

Conversely, if $L$ is invertible and \eqref{e:gor} holds, then
$B_f$ is integral and the pairing at every local generator of $L$
is perfect. Finally, over $\Z$ let $n$ denote
the absolute index of $L$ relative to $R$. Then
$D=n^2\disc R$ and $|\Nm\alpha|\,n^3=|\disc R|^{-1}$ by
\eqref{e:gor}, giving $t(f)=\disc R$. Over $\Z_p$ the same
argument gives $v_p(t(f))=v_p(\disc R)$.
\end{proof}

For a Gorenstein cubic order $R$ over $\Z$ put
\[
     q(R)=\#\{[L]\in\Pic R:[L]^3=[R^\vee]\},\qquad
     u(R)=\rk_{\Z}R^\times .
\]
By inversion, $q(R)$ is also the number of cube roots of the
class of the different.

\begin{prop}\label{p:mass}
For every nonzero $t$ we have
\begin{equation}\label{e:mass}
             \mathcal M(t)=2\sum_{\disc R=t}
                       \frac{3^{u(R)}}{|\Aut R|}\,q(R),
\end{equation}
where the sum runs over isomorphism classes of Gorenstein cubic
orders.
\end{prop}
\begin{proof}
Choose an ideal in each of the $q(R)$ classes. For each ideal
there are two orientations of a basis up to $\SL_3(\Z)$, and
the possible $\alpha$ form a torsor for $R^\times$. Rescaling
the basis by a unit changes $\alpha$ by a cube and changes
orientation by the sign of the norm. With the identification
of the algebra fixed, the stabilizer consists of the cube roots
of unity in $R$, all of norm one. Thus before
dividing by $|\Aut R|$ the mass is
\[
            2q(R)\frac{|R^\times/(R^\times)^3|}{|\mu_3(R)|}
                      =2q(R)3^{u(R)}.
\]
This proves the proposition.
\end{proof}

\subsection{The integral models in a rational orbit}

Fix $f$ over $\Q_p$ with $I=0$ and $t(f)=t\ne0$, and denote its
cubic algebra by $C_p$. Let $w_p(f)$ be the number of homothety
classes of lattices $g\Z_p^3$ for which $(\det g)^{-1}f(gx)$
satisfies our two integrality conditions. For each Gorenstein
order $R\subset C_p$ with $v_p(\disc R)=v_p(t)$, choose a
generator $\delta_R$ of $R^\vee$ and put
\[
                    H_R=C_p^\times/(\Q_p^\times R^\times).
\]
We claim that
\begin{equation}\label{e:w}
       w_p(f)=\sum_R|H_R[3]|\,\ind_{\alpha/\delta_R\in H_R^3},
\end{equation}
where we sum over actual orders, without identifying conjugates.
Indeed, by Lemma~\ref{l:indexform} the image of the lattice
under $l$ must be $zR$ for some $z\in C_p^\times$, and the
condition on $z$ is
\[
                    \alpha z^3/\delta_R\in(\det g)R^\times .
\]
It suffices to require membership in $\Q_p^\times R^\times$.
Indeed if the scalar is $a$, the form with coefficient $\alpha/a$
on the basis $l(ge_i)$ of $zR$ has invariant $t(\det g/a)^6$
by \eqref{e:index}. By \eqref{e:gor} its valuation is
$v_p(\disc R)=v_p(t)$. Thus $v_p(a)=v_p(\det g)$. As $z$ is taken modulo
$\Q_p^\times R^\times$, counting the cube roots gives \eqref{e:w}.

For $f$ over $\Q$, the contribution of its rational orbit to
$\mathcal M(t)$ is therefore
\begin{equation}\label{e:patch}
                \frac{\prod_p w_p(f)}
                     {|\operatorname{Stab}_{\PGL_3(\Q)}f|}.
\end{equation}
Indeed a collection of local lattices, standard at almost all
primes, determines a global lattice by intersection with $\Q^3$.
Local rescalings amount to a rational rescaling since every
fractional ideal of $\Z$ is principal. Orbits of the rational
stabilizer on the resulting lattice classes correspond to
integral orbits, with the same stabilizers.

We will show that for $t=\Delta_k$ we have $w_p(f)=0$ if $f$ is
insoluble, while for every soluble $f$ we have
\begin{equation}\label{e:localw}
              w_p(f)=\begin{cases}
                 \tau_p(E_k)&p\ne3,\\
                 9\tau_3(E_k)&p=3 .
              \end{cases}
\end{equation}
This will prove Theorem~\ref{t:prim} by \eqref{e:patch}, since
solubility over $\R$ is automatic and the rational stabilizer
is $E_k[3](\Q)$ by \cite[Proposition~28]{BS}.

\subsection{A cubic order attached to a point}\label{s:point}

We first construct integral models of soluble orbits. Given a point
$(a,b)$ on $E_k$, form
\[
             g(T)=T^3-3aT-2b,\qquad \disc g=-108k.
\]
In the cubic algebra $F[T]/(g)$ let $\theta$ denote the image of $T$, and put
\begin{equation}\label{e:point}
       f_{a,b}=\Tr\frac{(X+Y\theta+Z\theta^2)^3}{g'(\theta)} .
\end{equation}
For integral $a,b$ the polarization is integral and the Hessian
is primitive, with $t(f_{a,b})=-108k$, by \eqref{e:index} and
\eqref{e:gor} for the monogenic order generated by $\theta$.
Its class corresponds to $(a,b)$ modulo $3E_k$, up to sign, under \cite[Proposition~28]{BS}.

Here is a direct verification of the last assertion. The trace
against $1/g'(\theta)$ extracts the coefficient of $\theta^2$.
Writing $U=X+3aZ$, we get
\[
        f_{a,b}/3=U^2 Z-3a UZ^2+3a^2 Z^3+U Y^2+2bYZ^2 .
\]
On $Z=1$ the change $x=a-U,\ y=UY+b$ gives $y^2=x^3+k$.
The point $P_0=(1:0:0)$ maps to the origin. The tangent $Z=0$
at $P_0$ meets the cubic again at $Q_0=(0:1:0)$. In the chart
$Y=1$ we have $U=-2bZ^2+O(Z^3)$ at $Q_0$, so $Q_0$ maps to
$(a,-b)$. Thus $[3P_0-H]=[P_0-Q_0]=(a,b)$. The differential
$dU/(6UY+6b)=-dx/(6y)$ on $Z=1$ agrees up to sign with the
scaling by $3$ on the Jacobian. Replacing $b$ by $-b$ gives
the opposite class.

For the identity class we may use the form
\[
                       -X^3+3Y^2Z-27kZ^3 .
\]
For integral $k$ it has a rational flex and primitive Hessian
$X(Y^2+27kZ^2)$. To see that $t(f)=-108k$, use the product of
the ground field with the quadratic algebra given by $s^2=-27k$. On
the quadratic factor the form is $\Tr((Y+sZ)^3/(2s))$.

Apply this construction with $k'=(3/d_2)^6 k$ in place of $k$,
so that $-108k'=\Delta_k$. At a prime $p\ne3$ of bad reduction, $k'$
is integral and every representative of a nonzero class modulo
three has integral coordinates, since multiplication by three is
invertible on the formal group. At $3$ the formal logarithm of
$E_k$ identifies the subgroups with parameter in $3\Z_3$ and
$9\Z_3$ with these additive groups. The second is therefore three
times the first. Thus a representative of a nonzero class with
nonintegral coordinates on $E_k$ has valuations $-2$ and $-3$,
so it too has integral coordinates on $E_{k'}$. This proves the
existence of the required models at all primes of bad reduction.

\subsection{The local multiplicities away from \texorpdfstring{$3$}{3}}
\label{s:locp}

Fix $p\ne3$. First, every primitive model is soluble. On choosing
a generator of $L$, its reduction is $z\mapsto\lambda(z^3)$ on
$R/pR$, where $(x,y)\mapsto\lambda(xy)$ is a perfect pairing.
If $R/pR$ is \'etale we obtain a smooth plane cubic, which has
a point over $\F_p$. Otherwise let $J_0$ be the last nonzero
power of the nilradical. Then $J_0^2=0$, and $\lambda$ cannot
vanish on $J_0$ since the pairing is perfect. Choose $u\in J_0$
with $\lambda(u)\ne0$. Since
$\lambda((1+su)^3)=\lambda(1)+3s\lambda(u)$,
we again obtain a nonsingular zero. In either case the point
lifts by Hensel's lemma.

Conversely suppose $f$ is soluble. At a prime of good reduction
we have $v_p(\Delta_k)=0$. The algebra of the
three Hessian lines is unramified. Indeed the flexes form the
fibre of multiplication by three over the point of the local
Kummer class, and this fibre is unramified by good reduction.
The three Hessian lines partition the flexes into triples.

For the maximal order $R=\OO_p$, valuations identify $H_R$
with $\Z^d/\Z(1,\ldots,1)$, where $d$ is the number of field
factors. Over an unramified splitting field the three valuations
of the conjugates of $\alpha$ sum to zero modulo three by
\eqref{e:index}. Hence they are either all congruent or all
distinct modulo three. In the latter case the nonzero terms in
the diagonal cubic have distinct valuations, contrary to
solubility. Thus $\alpha$ represents a cube in $H_R$. Since
$\delta_R$ is a unit and $H_R$ is torsion free, \eqref{e:w}
gives $w_p(f)=1$.

At a bad prime we already know from Section~\ref{s:point} that
at least one order contributes to \eqref{e:w}. Put $r_0=v_p(\Delta_k)$,
$\delta=v_p(\disc C_p)$ and $h=(r_0-\delta)/2$, so that
$[\OO_p:R]=p^h$.

\lead{Unramified quadratic resolvent.}
Here we include the split resolvent. Since the resolvent has square class $-3k$, the cases to
consider are $r_0=2,4$. At $2$, an even valuation of $k$ with
odd part congruent to one modulo four gives unramified or
split resolvent, and valuation four then gives good reduction.
If $C_p$ is totally ramified it is tame and $\delta=2$.
There is just one order for either value of $r_0$, namely the
maximal order or its unique suborder of index $p$.
Indeed one can take a uniformizer $\pi$ with $\pi^3\in\Q_p$
by Hensel's lemma. The two orders are $\Z_p[\pi]$ and
$\Z_p[\pi^2]$, since the only two-dimensional subalgebra of
$\F_p[\pi]/(\pi^3)$ containing $1$ is spanned by $1,\pi^2$. The quotient of unit groups
is a $p$-group, while the valuation contributes $\Z/3\Z$ to
$H_R$. Thus $w_p=3$. In this case the quadratic resolvent has
square class $-3$, so $k$ is a local square.

Otherwise $C_p$ is unramified, and $h=1$ or $2$. Each Gorenstein
order of this index is obtained by distinguishing a degree-one
factor and taking
\[
                    R=\Z_p\times(\Z_p+p^h\OO_U)
\]
on $\Q_p\times U$, where $U$ is the complementary quadratic
algebra. Indeed if the image modulo $p\OO_p$ has dimension two,
the two idempotents lift and one obtains the displayed ring.
An image of dimension one is possible here only for $h=2$,
giving $\Z_p+p\OO_p$, which is not Gorenstein since the radical
modulo $p$ has square zero and dimension two.
If $C_p$ is an unramified cubic field, there is therefore no
such order, which is impossible for a soluble class. In the
split case the valuations of $\delta_R$ are $0,-h,-h$. As
$h=1$ or $2$, the unique exceptional coordinate modulo three
determines the distinguished factor even after adding a common
constant. Thus exactly one order contributes.
The $3$-torsion of $H_R$ comes from the quotient of the residue
unit groups of the quadratic algebra and the ground field. It has
order $\gcd(3,p-\chi)$, with $\chi=1$ for $U$ split and $-1$
otherwise. This equals three if $k$ is a local square and one
otherwise, since the resolvent has square class $-3k$.

\lead{Ramified quadratic resolvent.}
Now $C_p=\Q_p\times K_p$, with $K_p$ ramified quadratic, since
a totally ramified cubic would be tame. We have $0\le h\le2$.
There is just one soluble rational orbit locally. Indeed $M$
and $M^\vee$ are both ramified, so $E_k[3](\Q_p)$ is trivial.
Hence $E_k(\Q_p)/3E_k(\Q_p)$ is trivial too, as $p\ne3$.

The order $\Z_p\times(\Z_p+p^h\OO_{K_p})$ contributes one.
Its norm on units is surjective, so in \eqref{e:gor} a unit
multiple of a generator of the codifferent realizes the required
sextic invariant. The valuation quotient is torsion free and
the index on units is a power of $p$.
The only further Gorenstein order occurs when $h=1$ and is
\[
       R=\{(x,y)\in\Z_p\times\OO_{K_p}:x\equiv y\bmod\pi\},
\]
where $\pi$ is a uniformizer of $K_p$. To see this, if the
projection onto the quadratic factor has index $p^a$ then the
order is obtained by identifying its quotient with
$\Z_p/p^b\Z_p$ for some $a+b=h$. For $(a,b)=(0,2)$ this is
impossible since the Eisenstein polynomial of $\pi$ has no root
modulo $p^2$. For $(a,b)=(1,1)$ the order is the non-Gorenstein
order $\Z_p+p\OO_p$.

For the extra order the two residues must agree. Hence
$|H_R[3]|=\gcd(3,p-1)$ and its unit norms are precisely the
cubes of units. The order is generated by $\theta=(0,\pi)$,
since $1,\theta,\theta^2$ span a lattice of index $p$ by the
Eisenstein equation of $\pi$. If $p=2$ all units are cubes, so
this order contributes one. Otherwise $v_p(k)=3$ and we can take
$\pi^2=pu$ with $u$ a unit. The discriminant of $\theta$ is
$4p^3u^3$. Using the inverse derivative as in \eqref{e:point},
the possible $t$ are this discriminant times sixth powers of
units. Since the square class is already correct, the condition
is precisely that $-k/p^3$ be a cube modulo $p$.

For clarity, the resulting multiplicities at $p\ge5$ are
\[
\begin{array}{c|ccc}
 v_p(k)&0,1,5&2,4&3\\ \hline
 w_p&1&1+2\ind_{k\in\Q_p^{\times2}}&
       1+\#\{z\in\F_p:z^3=-k/p^3\}.
\end{array}
\]
At $2$, in order of the odd part of $k$ modulo eight, they are
\[
\begin{array}{c|rrrr}
 v_2(k)\backslash(k/2^{v_2(k)}\bmod8)&1&3&5&7\\ \hline
 0&3&1&1&1\\
 2&3&2&1&2\\
 3&2&2&2&2\\
 1,4,5&1&1&1&1 .
\end{array}
\]
These are precisely the Tamagawa numbers given by Tate's
algorithm \cite{Tate}. For $p\ge5$ the reduction types for
valuations one through five are $\mathrm{II},\mathrm{IV},
\mathrm{I}_0^*,\mathrm{IV}^*,\mathrm{II}^*$. At $2$ it suffices
to apply the algorithm to the four odd parts in the table,
since the units congruent to one modulo eight are sixth powers.
This proves \eqref{e:localw} away from $3$.

\subsection{A local mass formula}\label{s:localmass}

For the calculation at $3$ and again in the next section we will
use the following way of summing \eqref{e:w} over rational
orbits. Let $p$ be any prime, fix $C_p$, and put
\[
 V=C_p^\times/(\Q_p^\times C_p^{\times3}), \qquad
 D_0=(C_p^\times/\Q_p^\times)[3].
\]
Let $V_R$ be the image of $R^\times$ in $V$. If $C_p$ has $d$
field factors, then
\begin{equation}\label{e:smallw}
      |V|=3^{d-1}|3|_p^{-2}|D_0|,\qquad
      |H_R[3]|\,|V_R|=|3|_p^{-2}|D_0|.
\end{equation}
Indeed $C_p^\times/\Q_p^\times$ has discrete rank $d-1$ and
a compact open subgroup of $p$-adic dimension two. The quotient
$H_R$ has the same rank and finite torsion subgroup, and
$H_R/H_R^3=V/V_R$. This gives both assertions on taking the
indices of the subgroups of cubes.

Denote by $V(t)$ the set of classes $v$ of $\alpha$ in $V$
for which $t/((\disc C_p)^3(\Nm\alpha)^2)$ is a sixth power,
using any basis to calculate the discriminant. Equivalently,
$t$ has the square class of $\disc C_p$ and $t\Nm\alpha$ is
a cube. For any $\Aut(C_p)$-invariant weight $W$ on $V(t)$,
\begin{equation}\label{e:weightmass}
  \sum_{[f]}\frac{W(v_f)}{|\operatorname{Stab}_{\PGL_3(\Q_p)}f|}
    =\frac{2|\mu_3(\Q_p)|}{|D_0|\,|\Aut C_p|}
                          \sum_{v\in V(t)} W(v),
\end{equation}
where $[f]$ runs over rational local orbits with the given
algebra and invariant, and $v_f$ denotes the class obtained
from \eqref{e:trace}.

To prove this, fix an identification of the Hessian algebra
with $C_p$. A change of variables by $g$ replaces $l$ by $l\circ g$
and $\alpha$ by $\alpha/\det g$. Together with the rescalings
in \eqref{e:trace}, this allows us to fix one $\alpha$ in each
class. Up to determinant-one changes of variables, it remains
to choose the determinant of $l$, which has $2|\mu_3(\Q_p)|$
possible values by \eqref{e:index}.
The remaining rescalings are by $z\in C_p^\times$ with
$z^3\in\Q_p^\times$, accompanied by a change of variables of
determinant $z^{-3}$. Modulo scalars they form $D_0$ and act on
$\det l$ by multiplication by $(\Nm z)/z^3$. Dividing first by
$|D_0|$ and then by $|\Aut C_p|$ gives \eqref{e:weightmass}.
Indeed, for a finite group acting on
a finite set, the sum over the orbits of the reciprocal stabilizer
orders is the size of the set divided by the order of the group.

\subsection{The calculation at \texorpdfstring{$3$}{3}}\label{s:loc3}

By Section~\ref{s:point}, every soluble orbit has $w_3>0$.
By \cite[Proposition~28]{BS} and the formal group, these orbits
have total mass
\[
           \frac{|E_k(\Q_3)/3E_k(\Q_3)|}{|E_k[3](\Q_3)|}=3 .
\]
Since every orbit has positive mass, it suffices to check that those with $w_3>0$ have
total mass three and that each has $w_3=9\tau_3(E_k)$.

The following polynomials give power bases $1,\theta,\theta^2$
for the maximal orders, where $\theta$ is the class of $T$.
\[
\begin{array}{c|l|c}
 C_3&\text{polynomial}&v_3(\disc C_3)\\ \hline
 S&T^3-T&0\\
 B&T^3+T&0\\
 U&T^3-T-1&0\\
 L_\pm&(T-1)(T^2\mp3)&1\\
 A_+&T^3-3T+3&3\\
 A_-&(T+1)^3+2&3\\
 B_0&T^3+3T^2+3&4\\
 B_1,B_2,B_3&T^3+3T^2+c,\quad c=6,15,24&4\\
 D_1,D_2,D_3&T^3-c,\quad c=3,6,12&5
\end{array}
\]
The ramified field cases are Eisenstein. The algebras with a
linear factor correspond to the four quadratic \'etale algebras.
A cubic field with discriminant character $\chi$ corresponds,
by the affine action on its embeddings, to a line in
$H^1(\Q_3,\F_3(\chi))$. This space has dimension
two for the trivial and cyclotomic characters and one otherwise,
by local duality and the Euler characteristic formula. Besides
the unramified field $U$ the three cyclic fields are $B_1,B_2,B_3$,
distinguished by their norm lines modulo cubes, which contain
$6,15,24$, respectively. The four pure cubic fields $A_-,D_i$
correspond to the four Kummer lines generated by $2,3,6,12$.
The other two characters give $A_+,B_0$. Also $|D_0|=3$
for $L_-,A_-,D_i$, and $|D_0|=1$ otherwise. Indeed in a cubic
field the map $z\mapsto z^3$ embeds $D_0$ in
$\Q_3^\times/\Q_3^{\times3}$ with image the corresponding
Kummer line in the pure case and trivial image otherwise.
For a product one may normalize a linear component to one.

Put $e=v_3(\Delta_k)$ and $u=\Delta_k/3^e\bmod 9$. For each algebra
set $h=(e-v_3(\disc C_3))/2$. If $h$ is a nonnegative integer,
start a counter $m(v)$ at zero for each $v\in V$.
\begin{enumerate}
\item For $0\le i\le h$ and $0\le j<3^i$, take the basis
\[
             b=(1,3^i\theta,j\theta+3^{h-i}\theta^2).
\]
Discard it unless all products $b_s b_t$ have integral coordinates
in this basis. By Hermite normal form modulo the span of $1$
this lists the orders $R$ of index $3^h$.
\item In the basis $b_s^*$ trace-dual to $b$ take $\delta=\sum_s a_s b_s^*$
with $0\le a_s<9$. Let $W$ consist of the distinct classes in
$V$ of those $\delta$ for which $D_\delta=\det(\Tr(\delta b_s b_t))$
is a unit. Discard $R$ if $W$ is empty. Otherwise add
$9|D_0|/|W|$ to $m(v)$ for each $v\in W$.
\end{enumerate}
Indeed $D_\delta$ is a unit precisely when $\delta R=R^\vee$.
Generators congruent modulo $9R^\vee$ differ by a factor in
$1+9R$, hence by a cube in $C_3^\times$ by the $3$-adic logarithm.
Thus $W$ is empty unless $R$ is Gorenstein, in which case
$W=\delta_R V_R$. Hence $m(v)=w_3(f)$ for every orbit of class
$v$ by \eqref{e:w} and \eqref{e:smallw}. To compute $V$, take
valuations modulo three and units modulo nine up to cubes in
each factor, then quotient by the classes of $2$ and $3$.

The same determinant gives the column $u$. Indeed, for
$d_b=\disc b$ we have $D_\delta=d_b\Nm\delta$, whence
\[
             d_b^3(\Nm\delta)^2=d_bD_\delta^2 .
\]
For the generators just selected this has valuation $e$. Its
class modulo sixth powers is independent of the basis and the
representative of $v$. Thus its unit part modulo nine gives the unique $u$ for which $v\in V(\Delta_k)$,
since the sixth powers of units are $1+9\Z_3$.

In all we find $174$ embedded Gorenstein orders. By \eqref{e:weightmass}
each positive counter contributes $2/(|D_0|\,|\Aut C_3|)$ to the
mass in its column. In each of the $36$ cases the mass is three
and all positive counters are equal. The table gives their
common value divided by nine.
\begin{equation}\label{e:table3}
\begin{array}{c|ccc|ccc}
 e\backslash u&1&4&7&2&5&8\\ \hline
 9 &1&2&1&1&2&1\\
10 &1&1&1&1&1&1\\
11 &1&1&1&3&3&3\\
12 &3&2&1&3&2&1\\
13 &1&1&1&3&3&3\\
14 &1&1&1&1&1&1
\end{array}
\end{equation}
For instance, when $(e,u)=(9,1)$ only $L_+$ and $A_+$ occur,
each with one class and counter nine. Their masses are one and
two, respectively. The largest order index needed is $3^7$.
The entries agree with $\tau_3(E_k)$ by Tate's algorithm
\cite{Tate} applied to $k=3^{e-9}k_3$, where $k_3\equiv2u\bmod9$.
This proves \eqref{e:localw} at $3$, completing the proof of
Theorem~\ref{t:prim}.

\section{Average size of \texorpdfstring{$3$}{3}-Selmer groups}\label{s:genus}

We first suppose that $k$ is sixth-power-free and that neither
$k$ nor $-3k$ is a square. The isogeny exact sequence
\cite[(22)]{BES} then gives \eqref{e:exact}, since
$E'_k[\ph](\Q)=0$. For arbitrary $k\ne0$ the same sequence gives
$S_k\le A_k B_k$.

\subsection{The cubics with irreducible Hessian}

By Section~\ref{s:fundforms} the cubics with reducible Hessian
account for exactly $A_k$ Selmer elements. If the Hessian is
irreducible, its algebra is a cubic field of discriminant in the
square class of $\Delta_k$, i.e., of $-3k$. It is complex for $k>0$ and totally real for $k<0$,
and has no nontrivial automorphisms. Hence for any order $R$ in
such a field we have $3^{u(R)}=9/\nu$. Comparing \eqref{e:prim} and \eqref{e:mass}
therefore gives
\begin{equation}\label{e:orders}
                     S_k-A_k=\frac{2}{\nu\tau(E_k)}
                          \sum_{\disc R=\Delta_k}^{*} q(R),
\end{equation}
where the asterisk indicates that we sum over isomorphism classes
of Gorenstein orders in cubic fields.

We can now see the distinction between the two examples in the
introduction. For $k=17$ and $137$ there are in each case $15$
orders in the sum in \eqref{e:orders}, lying in four cubic fields.
For $k=17$ the class of the different is a cube in ten of the
orders, and the sum of $q(R)$ is $72$. For $k=137$ it is a cube
in none of the orders. Since $\tau(E_{17})=6$, formula
\eqref{e:orders} gives $S_{17}-A_{17}=8$ and $S_{137}-A_{137}=0$,
as asserted.\footnote{One can compute these sums by enumerating
the suborders of the required index in each maximal order and
testing whether the image of the trace dual in $\Pic R/3\Pic R$
is zero. If it is, the contribution is $|\Pic R[3]|$.}

We recall the result on cubic orders we need from \cite{C}. For
each prime $p$, let $\delta_{R_p}$ generate $R_p^\vee$ over
$R_p=R\otimes\Z_p$, and put
\begin{equation}\label{e:pointnorm}
  n_p(R_p)=[\Z_p^\times:\Nm R_p^\times]\,
       \ind_{\Delta_k\Nm\delta_{R_p}\in\Nm R_p^\times},\qquad
                    q_0(R)=\prod_p n_p(R_p).
\end{equation}
Here $\Delta_k=\disc R$. In writing $n_p(R_p)$ we suppress its
dependence on $\Delta_k$, whose unit part at $p$ may also matter.
For fixed index in the maximal order and
fixed conductor of the normal closure over the quadratic
resolvent, \cite[Theorem~10]{C} allows us to replace $q(R)$
by $q_0(R)$ in the mean, even upon imposing congruence
conditions on the discriminant. We first evaluate the resulting
sum \emph{for each} $k$.

\begin{prop}\label{p:mainterm}
Suppose $k$ is sixth-power-free and neither $k$ nor $-3k$ is a square. Then
\begin{equation}\label{e:mainterm}
          \frac{2}{\nu\tau(E_k)}\sum_{\disc R=\Delta_k}^{*} q_0(R)
                         =3r_k(B_k-1).
\end{equation}
\end{prop}

For example, the right side of \eqref{e:mainterm} is $8/3$ for
both $k=17$ and $k=137$, since $r_k=A_k/B_k=1/9$ in each case
by \cite[(21)]{BES}. We saw that $S_k-A_k$ takes the values $8$
and $0$, respectively. Thus the passage from $q(R)$ to $q_0(R)$
requires averaging.

\subsection{Summation over the local orders}

Fix a cubic \'etale algebra $C_p$ over $\Q_p$ having discriminant
in the square class of $\Delta_k$. Let $w_p$ denote the right side
of \eqref{e:localw}. We claim that
\begin{equation}\label{e:sumlocal}
  \sum_{R_p} n_p(R_p)=
  \begin{cases}
  w_p\,|3|_p\, c_p&\text{if $C_p$ arises from an element of $L_p$,}\\
  0&\text{otherwise}.
  \end{cases}
\end{equation}
Here we sum over all embedded Gorenstein orders in $C_p$ whose
discriminant has valuation $v_p(\Delta_k)$, without identifying
conjugate orders.

To prove \eqref{e:sumlocal}, we count integral models in the
rational orbits over $\Q_p$ having algebra $C_p$ and invariant
$\Delta_k$, with the weights of \eqref{e:weightmass}. We use the
notation of Section~\ref{s:localmass}. By \eqref{e:w} the
contribution of $R_p$ to $w_p(f)$ is $|H_{R_p}[3]|$ if the class
of $\alpha$ belongs to $\delta_{R_p}V_{R_p}$, and zero otherwise.
The fraction of classes in this coset for which $\Delta_k\Nm\alpha$
is a cube is
\[
       \frac{n_p(R_p)}{[\Z_p^\times:(\Z_p^\times)^3]}.
\]
Indeed the norm takes the classes uniformly onto the coset
of $\Nm R_p^\times$ modulo unit cubes specified by the generator,
and $\Delta_k\Nm\delta_{R_p}$ is a unit. Since
$[\Z_p^\times:(\Z_p^\times)^3]=|\mu_3(\Q_p)|/|3|_p$,
applying \eqref{e:weightmass} to the sum in \eqref{e:w} and
using \eqref{e:smallw} gives total mass
\begin{equation}\label{e:masscompare}
                 \frac{2}{|3|_p\,|\Aut C_p|}
                              \sum_{R_p}n_p(R_p).
\end{equation}

On the other hand, only soluble rational orbits contribute, and
each has $w_p$ models. The total mass of soluble rational orbits,
before restricting the algebra, is
\[
       \frac{|E_k(\Q_p)/3E_k(\Q_p)|}{|E_k[3](\Q_p)|}=|3|_p^{-1}.
\]
The map from this quotient to $L_p$ is onto with equal fibres.
If $C_p$ occurs, the number of elements of $L_p$ giving $C_p$ is
$2|M^\vee(\Q_p)|/|\Aut C_p|$. Indeed the zero class gives an
algebra with a rational factor, while each nonzero line gives
two classes. When $M^\vee$ is split the corresponding automorphism
orders are six and three, respectively, and otherwise they are
two and one. Thus \eqref{e:masscompare} is zero if $C_p$ does
not occur, and otherwise equals
\[
                 \frac{2w_p}{|3|_p\,|\Aut C_p|}
                       \frac{|M^\vee(\Q_p)|}{|L_p|}.
\]
The last ratio is $|3|_p c_p$, since the product of the local
ratios for $\phi$ and $\ph$ is $|3|_p^{-1}$. This proves
\eqref{e:sumlocal}.

\begin{proof}[Proof of Proposition~\ref{p:mainterm}]
The cubic fields satisfying the local conditions in
\eqref{e:sumlocal} at all primes are in bijection with the pairs
$\{b,-b\}$ of nonzero elements of $\BB_k$. Indeed, the action on
the three embeddings of a cubic field with the prescribed quadratic
resolvent is of the form $j\mapsto\chi_{-3k}(\sigma)j+b_\sigma$
on $\F_3$, where $\chi_{-3k}$ is the quadratic character of
$\Q(\sqrt{-3k})$. Changing the numbering changes $b$ by a
coboundary and possibly a sign. The same description holds
locally, so the condition on the algebra at $p$ is precisely
$b_p\in L_p$. There is no condition at infinity.

For each field, the local orders patch uniquely to a global
order and there is no automorphism of the field to divide out.
The sum of $q_0(R)$ over its orders of discriminant $\Delta_k$ is
therefore
\[
            \prod_{p<\infty} w_p |3|_p c_p
                  =9\tau(E_k)\cdot\frac13\cdot\nu r_k.
\]
Multiplying by $2/(\nu\tau(E_k))$ gives $6r_k$ per field.
There are $(B_k-1)/2$ fields, proving \eqref{e:mainterm}.
\end{proof}

\subsection{Averaging with the square part fixed}

Let $\Sigma$ be acceptable. Write any $k\in\Sigma$ uniquely as
$k=n^2u$ with $n>0$ and $u$ squarefree. Fix $n$ and the sign of $k$.
Writing $n=g^3 n_0$ with $n_0$ cube-free, we have
\[
                 k=g^6 k_0,\qquad k_0=n_0^2u .
\]
Then $k_0$ is sixth-power-free, and the change of variables
$(x,y)\mapsto(g^2x,g^3y)$ identifies the curves and their
isogenies. Hence for $u\notin\{1,-3\}$ we may use \eqref{e:orders} and
\eqref{e:mainterm} with $k_0$ in place of $k$.

Outside the primes dividing $6n$ and the finitely many exceptional
primes for $\Sigma$, the only condition on $u$ is squarefreeness.
At the remaining primes subdivide into residue classes, fixing
also $u$ modulo four, and at $p\mid 6n$ the valuation of $k_0$
and its unit part modulo sixth powers. Each nonempty piece is
acceptable as a set of $k$ and has positive density by the
squarefree sieve. On it $r_k=r$, $\tau(E_k)$ and $\tau(E'_k)$
are constant. Indeed at $p\nmid 6n$ both curves have good
reduction or reduction of type $\mathrm{II}$.

Omit for the moment $u=1,-3$. Let $d$ be the discriminant of
$\Q(\sqrt{-3u})$. Put $j=\gcd(3,u)$ and let $\epsilon=1$ if
$u\equiv1\bmod4$ and $\epsilon=2$ otherwise. Then
\[
 d=-3\epsilon^2u/j^2,\qquad
 \Delta_{k_0}=d\,a^2,\qquad
 a=\frac{6n_0j}{\epsilon}\left(\frac{3}{d_2}\right)^3 ,
\]
where $d_2$ is defined by \eqref{e:Tk} for $k_0$. Thus $a$ is
fixed on each piece and is integral, since $d_2=2$ implies
$4\mid n_0$ and $\epsilon=1$. An order $R$ in a cubic field $C$
occurring in \eqref{e:orders} for $k_0$ satisfies
\[
            \disc C=df^2,\qquad [\OO_C:R]=m,\qquad fm=a .
\]
The residue conditions on $u$ become congruences on $d$, and
fundamentality of $d$ ensures squarefreeness of $u$ away from
the prescribed primes. The bound $|k|\le X$ becomes a bound on
$|d|$ proportional to $X$. Applying \cite[Theorem~10]{C} for each
of the finitely many $f,m$ therefore allows us to replace $q(R)$
by $q_0(R)$ in the sum over the piece with error $o(X)$.

By Proposition~\ref{p:mainterm} and Cassels's formula
$A_k=r B_k$ \cite[(21)]{BES}, we obtain
\[
          \av_k(S_k-A_k)=3r\,\av_k(B_k-1)
                       =3\,\av_k(A_k-r)=3 .
\]
Indeed $\av_k A_k=1+r$ by \cite[Theorem~2]{BES}, applied to the
piece before deleting the at most two exceptional parameters.
Their omission does not affect the average.

\subsection{Removing the restriction on the square part}

Put $K=\Q[T]/(T^2-u)$ and $h_3(u)=|\Cl(K)[3]|$, with
$h_3(1)=1$. If $\omega(n)$ denotes the number of distinct prime
divisors of $n$, we claim that
\begin{equation}\label{e:bound}
                         A_k+B_k\ll 3^{\omega(n)}h_3(u).
\end{equation}
Indeed $\BB_k$ embeds by Kummer theory in the kernel of the norm
$K^\times/K^{\times3}\to\Q^\times/\Q^{\times3}$, since the
restriction of scalars of $\mu_3$ from $K$ is the direct sum of
the diagonal $\mu_3$ and the norm kernel, which has character
$\chi_{-3}\chi_u=\chi_{-3u}$ and is thus isomorphic to $M^\vee$.
At a nonsplit prime the valuation is divisible by three, since
the residue degree is one or two. At a split prime the two valuations sum to zero modulo
three. If $p\nmid 6n$ splits, there is good reduction, so the
local condition is unramified and both valuations vanish modulo three.

Let $s$ be the number of split primes $p\ge5$ dividing $n$. There are
thus $O(3^s)$ valuation vectors modulo three. For a fixed vector
any two representatives have quotient $\beta$ with
$(\beta)=\mathfrak a^3$. Since $[\mathfrak a]\in\Cl(K)[3]$ and
the number of units modulo cubes is bounded absolutely, we get
$B_k\ll3^s h_3(u)$. By \cite[Proposition~28]{BES} applied to $k_0$, a factor
$c_p>1$ at $p\ge5$ occurs only at an inert prime dividing $n$
and is then three. Thus $r_k\ll3^{\omega(n)-s}$. Now
$A_k\le3r_k B_k$ by \cite[(21)]{BES}, proving \eqref{e:bound}.

For squarefree $u\ne1$, the field $K$ has discriminant $u$
or $4u$ and determines $u$. Thus \cite[Theorem~4]{B} gives
$\sum_{0<|u|\le Z,\ u\ {\rm squarefree}}h_3(u)^2\ll Z$.
Since $S_k\le A_kB_k$, it follows from \eqref{e:bound} that
\begin{equation}\label{e:tail}
 \sum_{\substack{0<|k|\le X\\ n>Y}}(A_k^2+B_k^2+S_k)
      \ll X\sum_{n>Y}\frac{9^{\omega(n)}}{n^2}
      \ll_\eps XY^{-1+\eps}.
\end{equation}
The two exceptional square classes $u=1,-3$ contribute
$O_\eps(X^{1/2+\eps})$ by \eqref{e:bound}.

On each piece with $n$ fixed we have proved
\begin{equation}\label{e:both}
 \sum_k(S_k-A_k-3)=o(X),\qquad
 \sum_k(A_k-1-r_k)=o(X),
\end{equation}
where $0<|k|\le X$. Any further restriction on the triple
$(r_k,\tau(E_k),\tau(E'_k))$ selects a union of whole pieces.
Since $r_k\le3A_k$
by \cite[(21)]{BES}, \eqref{e:tail} bounds the tails of both
sums absolutely. Summing first over $n\le Y$ and then letting
$Y$ tend to infinity proves \eqref{e:both} for the resulting
family, with no uniformity needed in the asymptotics for fixed $n$.
This proves Theorem~\ref{t:difference}. The mean of $r_k$ exists
by the same truncation, since each piece has a density and $r_k$
is constant on it. Adding the two identities gives, for any
such family of positive density,
\begin{equation}\label{e:avgr}
                 \av_k S_k=4+\av_k r_k .
\end{equation}

\subsection{Proof of Theorem~\ref{t:ratio}}

On $T_m$ we have $r_k=3^m$, which gives the first assertion
by \eqref{e:avgr}. For the second, the dual isogeny is identified
up to sign with $\phi_{-27k}$ under the isomorphism
$E_{3^6 k}\simeq E_k$. Hence $r_{-27k}=1/r_k$, since the global
Selmer ratio of multiplication by three is one. Multiplication
by $-27$ maps $\Sigma\cap T_m$ bijectively to
$(-27\Sigma)\cap T_{-m}$, interchanging the two Tamagawa
products. The set $-27\Sigma$ is acceptable,
and the bound on the absolute value is multiplied by $27$.
This gives the second assertion, including when the original
parameters are sixth-power-free.\hfill$\square$

\subsection{The local factors and the proof of Theorem~\ref{t:tau}}
\label{s:products}

For $k$ sixth-power-free, the finite local factors of the isogeny
ratio are
\[
        c_p(\phi_k)=
        3^{\ind_{p=3,\ 27\mid k}}\frac{\tau_p(E_{-27k})}{\tau_p(E_k)}
\]
by \cite[Proposition~27]{BES}. For arbitrary $k\ne0$, first remove
sixth powers of $p$. The probabilities that $v_p(k)$ is congruent
to $e=0,\ldots,5$ modulo six are
\[
             \frac{(1-p^{-1})p^{-e}}{1-p^{-6}} .
\]
These are also the probabilities of the six valuations when
we condition on $p^6\nmid k$. In either case the unit part is
uniform. Thus the local calculations are the same for the two
orderings.

Write $P_p$ for the $p$-th factor in \eqref{e:generating}.
At $2$ and $3$ the tables in Sections~\ref{s:locp} and~\ref{s:loc3}
and \cite[Proposition~28]{BES} give
\begin{align*}
 63P_2(x,y,z)&=35+8x+10z+10yz^{-1},\\
 728P_3(x,y,z)&=270+253z+z^2+(162+6z)x+(9+27z^{-1})y .
\end{align*}
Here we average over the four odd residues modulo eight at $2$,
and over the six unit residues modulo nine at $3$. In the latter
table the unit of $\Delta_k$ is $-4$ times the unit of $k$
modulo nine.

For $p\ge5$ put
\[
       a_p=\frac{(1-p^{-1})(p^{-2}+p^{-4})}{1-p^{-6}},\qquad
       b_p=\frac{(1-p^{-1})p^{-3}}{1-p^{-6}} .
\]
Then
\begin{equation}\label{e:largelocal}
 P_p(x,y,z)=
 \begin{cases}
  1+\dfrac{a_p}2(y-1)+\dfrac{b_p}3(x^2-1)&p\equiv1\bmod3,\\[4pt]
  1+\dfrac{a_p}2(z+yz^{-1}-2)+b_p(x-1)&p\equiv2\bmod3.
 \end{cases}
\end{equation}
Indeed, only valuations two and four, of combined probability
$a_p$, and valuation three, of probability $b_p$, can contribute
a nontrivial monomial. For valuations two and four the Tamagawa
number is three or one according as the unit part is a square
or a nonsquare. The two isogenous curves give the same value if
$p\equiv1\bmod3$, and opposite choices otherwise. For valuation
three the two Tamagawa numbers coincide. They are both two if
$p\equiv2\bmod3$. Otherwise they are four or one according as
the unit part is a cube or a noncube.

The product \eqref{e:generating} converges absolutely and locally
uniformly for $z\ne0$ and bounded $x,y$, since $a_p+b_p\ll p^{-2}$.
For finitely many primes the local distributions are independent
by the Chinese remainder theorem, also when the sign is prescribed.
For the sixth-power-free family this follows by the elementary
sieve for sixth powers. A nontrivial factor at $p>L>3$ requires
$p^2\mid k$, hence $n>L$. By \eqref{e:tail}, the sum of $1+r_k$
over such $k$ is $O_\eps(XL^{-1+\eps})$. The same bound holds
with the product of ratios restricted to $p\le L$, since this
product is $O(3^{\omega(n)})$. This justifies passage to the
infinite product in both families.

Consequently the relative density of $U_t$ within either sign
is $P_{ij}(1)$, and the mean of the finite product of the ratios
on $U_t$ is
$P_{ij}(3)/P_{ij}(1)$. Every $i,j\ge0$ occurs with positive
density. For instance, take $i$ primes congruent to two modulo
three with valuation three and $j$ further primes with valuation
two and square unit part, all greater than three. At $2$ and $3$
take local conditions giving Tamagawa number one, and away from
the chosen primes require squarefreeness. Theorem~\ref{t:tau} follows
from \eqref{e:avgr} by including the real factor.\hfill$\square$

For example, in the case $t=1$ we simply set $x=y=0$.
The factors at primes congruent to one modulo three cancel, giving
\[
 \frac{P_{00}(3)}{P_{00}(1)}
 =\frac{13}{9}\cdot\frac{519}{262}
   \prod_{\substack{p\ge5\\p\equiv2\bmod3}}
         \frac{1+a_p/2-b_p}{1-a_p/2-b_p}.
\]

The same product \eqref{e:generating} gives the densities in Table~\ref{tab:ratio}.
Indeed $\mu(T_m^-)$ and $\mu(T_m^+)$ are half the coefficients
of $z^m$ and $z^{m+1}$, respectively, in $P(1,1,z)$. For both
tables one may truncate the product at $L=10^7$. The probability
of a nontrivial factor beyond $L$ is at most $2/L$, and the
omitted factors at $(1,1,3)$ have product at most $\exp(1/L)$.
Thus if $d_L,n_L$ denote the truncated coefficients at $z=1,3$,
then
\[
 d_L(1-2/L)\le P_{ij}(1)\le d_L+2/L,\qquad
 n_L(1-2/L)\le P_{ij}(3)\le n_L+10/L .
\]
Indeed, write $Z$ for the product of the local ratios beyond
$L$, and $A$ for the event that some omitted monomial is
nontrivial. Since $Z=1$ off $A$, we have
$\mathbb E[Z\ind_A]\le\exp(1/L)-1+2/L$. The product of the
expectations through $L$ is less than three.
For Table~\ref{tab:ratio} one may retain only the powers
$z^{-13},\ldots,z^{13}$ at each multiplication. The factors at
$2$ and $3$ together give exponents between $-2$ and $3$. To
leave the indicated range at least eleven further primes must
give nonzero exponents. By independence the discarded mass is
at most $(\sum_{p\ge5}a_p)^{11}/11!<10^{-14}$, since
$a_p\le p^{-2}$ and $\sum_{n\ge5} n^{-2}<1/4$. These bounds
suffice for the four decimal places displayed.

\subsection{Proof of Theorem~\ref{t:main}}

By setting $x=y=1$ and $z=3$ in the local factors above, we obtain
\[
 P(1,1,3)=\frac{229}{189}\cdot\frac{309}{182}
       \prod_{\substack{p\ge5\\p\equiv2\bmod3}}
                            \left(1+\frac23 a_p\right)=\rho .
\]
Including the real factor in \eqref{e:avgr} gives $4+\rho/3$
for positive $k$ and $4+\rho$ for negative $k$. The two
signs occur equally often. This proves Theorem~\ref{t:main}.
\hfill$\square$

\subsection*{Acknowledgments}

This work (along with \cite{B,C}) represents a human--AI collaboration between the author and Claude and~GPT. The key ideas were human, but the computations were greatly aided by AI.  We thank Levent~Alp\"oge, Arul Shankar, and Ari Shnidman for many helpful conversations. We also thank the National Science Foundation for its kind support (Grant DMS-2302590).


\begin{thebibliography}{99}

\bibitem{ABS} L. Alp\"oge, M. Bhargava, and A. Shnidman,
\href{https://arxiv.org/abs/2210.10730}{Integers expressible as the sum of two rational cubes} (with an appendix by A.\ Burungale and C.\ Skinner), arXiv:2210.10730.
\bibitem{B} M. Bhargava,
\href{https://hexagonmath.org/2612.02815v1}{Ternary cubic forms and the second moment of $3$-torsion in class groups of quadratic fields},
Hexagon preprint \texttt{hexagon:2612.02815v1}, December 2026.
\bibitem{C} M. Bhargava,
\href{https://hexagonmath.org/2612.03646}{The average number of $3$-torsion elements in the class groups of cubic fields},
Hexagon preprint \texttt{hexagon:2612.03646}, December 2026.
\bibitem{BES} M. Bhargava, N. D. Elkies and A. Shnidman,
\href{https://doi.org/10.1112/jlms.12271}{The average size of the $3$-isogeny Selmer groups of elliptic curves $y^2=x^3+k$}, \emph{J. Lond. Math. Soc.} (2) \textbf{101} (2020), 299--327. 
\bibitem{BS} M. Bhargava and A. Shankar,
\href{https://annals.math.princeton.edu/wp-content/uploads/annals-v181-n2-p04-p.pdf}{Ternary cubic forms having bounded invariants, and the existence of a positive proportion of elliptic curves having rank 0}, \emph{Ann. of Math.} (2) \textbf{181} (2015), 587--621.
\bibitem{KS} P. Koymans and A. Smith,
\href{https://arxiv.org/abs/2405.09311}{Sums of rational cubes and the $3$-Selmer group}, arXiv:2405.09311.
\bibitem{P} C. Pagano,
\href{https://github.com/google-deepmind/superhuman/blob/main/cohen_lenstra/second_moment_3_torsion.pdf}{The second moment of the $3$-torsion in class groups of quadratic fields is bounded}, preprint, December 3, 2026.
\bibitem{Tate} J. Tate,
{Algorithm for determining the type of a singular fiber in an elliptic pencil},
Modular Functions of One Variable IV, {\em Lecture Notes in Mathematics}
\textbf{476}, Springer, 1975, 33--52.
\end{thebibliography}
\end{document}